\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=23mm]{geometry}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\newcommand{\fitformula}[1]{\begingroup\setbox0=\hbox{$\displaystyle #1$}%
\ifdim\wd0>0.94\linewidth\resizebox{0.94\linewidth}{!}{\box0}\else\box0\fi\endgroup}
\hypersetup{pdftitle={A uniform interlacing range for complete split graphs},
  pdfauthor={Mingon Kim},pdflang={en}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\ii}{\mathrm i}

\newcommand{\RR}{\mathbb R}

\newcommand{\cl}{\mathcal C}

\newcommand{\fall}[2]{#1^{\underline{#2}}}

\title{A uniform interlacing range for complete split graphs}
\author{Mingon Kim\\[2pt]\small Independent researcher, Busan, Republic of Korea}
\date{December 13, 2026\\[3pt]\small Lean 4 proof available at \href{https://aixiv.online/abs/2612.04105v1}{aiXiv 2612.04105v1}}
\begin{document}
\maketitle
\begin{abstract}
For complete multipartite graphs with $k$ singleton parts and one part of
size $n$, we study how the zeros of the symmetric edge polytope's Ehrhart
polynomial move upon adding a singleton. For $1\le k\le64$ and $n\ge k$
the two rows strictly interlace on the canonical line. A determinant
test, followed by Newton interpolation in $n-k$, reduces all sizes in
this range to $2{,}080$ univariate positivity tests. We derive the required
Ehrhart series directly from lattice points by a pair of adjoint
operators. A Lean 4 proof starts from the convex hull of the oriented
edge differences. The unrestricted conjecture remains open in this work.
\end{abstract}

\section{The graph pair and its polynomial}
For a graph $G$ on $N$ vertices let
$P_G=\operatorname{conv}\{\pm(e_i-e_j):ij\in E(G)\}$. Write $E_G(q)$
for the number of lattice points of $qP_G$ at integers $q\ge0$,
extended polynomially to $q\in\mathbb C$. Its degree for connected $G$ is
$N-1$. We write $S(k,n)=K_{1^k,n}$, with $k,n\ge1$,
$E_{k,n}=E_{S(k,n)}$, $d=n+k-1$, and $\cl=-\tfrac12+\ii\RR$.
For polynomials of successive degrees, $F\prec G$ means that their zeros
are simple, lie on $\cl$, and strictly alternate there, with the two
extreme zeros belonging to $G$.

\begin{theorem}\label{main}
If $1\le k\le64$ and $n\ge k$, then $E_{k,n}\prec E_{k+1,n}$.
\end{theorem}

The previous note \cite{prior} tested a finite list of pairs using
dyadic intervals. The proof below uses no finite list of interlacing
instances as an induction hypothesis. Its finite verification concerns
coefficient identities and positivity on a whole half-line.

K\"olbl asks about the indicated one-vertex extension in the last sentence
of Conjecture~4.8 \cite{Koelbl}. Earlier results of
Higashitani--Kummer--Micha{\l}ek \cite{HKM} give important starting
families and recurrences. Counterexamples of Ziegler and Davis to
broader assertions involve at least two parts of size greater than one
\cite{Ziegler,Davis}. These graphs fall outside the pair in
Theorem~\ref{main}. We give the formulas used in the proofs so that the
choices of normalization and the signs in the certificates can be checked.

Put $r=k-1$ and $c_j=4^{-j}\binom{2j}{j}$. The gamma expansion of the
Ehrhart numerator, $h^*(t)=\sum_j\gamma_jt^j(1+t)^{d-2j}$, gives
\begin{equation}\label{gamma}
 \gamma_j=\binom{2j}{j}\sum_{b=0}^j\binom nb\binom r{2j-b}.
\end{equation}
An out-of-range binomial coefficient is zero.
One may deduce \eqref{gamma} from the suspension formula and the
description of the interior polynomial by matching supports
\cite{OT1,OT2}. After one singleton has been removed, a set of $2j$
vertices supports a perfect matching across a two-coloring precisely
when the colors balance and at most $j$ of the vertices belong to
the large part. We give a direct count below. This proof is also the
one used in our formal verification.

\subsection*{Counting integer points}
Delete the coordinate of a distinguished singleton, called the root.
The omitted coordinate is determined by the zero-sum condition.
For $u\in\mathbb Z^n$ and $v\in\mathbb Z^r$, write
$A=\sum u_i^+$, $B=\sum u_i^-$, $C=\sum v_i^+$, and $D=\sum v_i^-$,
where $x^+=\max(x,0)$ and $x^-=\max(-x,0)$. Then $(u,v)$ belongs
to the projected dilation by $m$ precisely when
\begin{equation}\label{capacity}
             A+B\le m,\qquad A+C\le m,\qquad B+D\le m .
\end{equation}
Necessity follows by convexity, since each oriented edge satisfies
the inequalities with $m=1$. For sufficiency suppose $m>0$.
If a nonzero coordinate of $u$ and one of $v$ have opposite signs,
subtract their oriented edge, reducing all three quantities by one.
Otherwise, if $u$ has a nonzero coordinate, reduce its magnitude
by one using the root. For example, if $A>0$ then $D=0$ and
$B+D\le m-1$. If $u=0$, cancel two opposite signs of $v$ when
possible, or use the root for one nonzero entry.
These steps give induction on $m$, with unused steps filled by the
origin, which is the midpoint of opposite edge vectors.
This also proves integrality of the decomposition.

Work with formal power series in $t$. Write
\[
 W=(1-t)^{-1},\qquad z=tW,\qquad w=tW^2,\qquad U=(1+t)W.
\]
For a function $f$ on the nonnegative integers define
\[
 Rf(a)=\sum_{i<a}f(i)-zf(a),\qquad
 Lf(a)=\sum_{i\ge0}t^if(a+i)-Wf(a).
\]
A subscript 1 or 2 denotes action in the corresponding variable.
Set $\mathcal D H=\sum_{s\ge0}t^s H(s,s)$. The generating function
of the counts in \eqref{capacity} is
\begin{equation}\label{grid}
 \mathcal D\big[(U+L_1+L_2)^n(U+R_1+R_2)^r\,1\big].
\end{equation}
Indeed, let $a,b$ be budgets for the positive and negative sums of
$v$. Each coordinate of $v$ either vanishes or uses a positive amount
of one budget, giving $U+R_1+R_2$. Next put $s=m-A-B$.
The two budgets become $s+B,s+A$. Each nonzero coordinate of $u$
of magnitude $i$ increases one of these budgets by $i$ at cost $t^i$.
This gives $U+L_1+L_2$, and summing over $s$ gives \eqref{grid}.
Each coefficient requires only finite sums.

\subsection*{A diagonal calculation}
For $\langle f,g\rangle=\sum_{s\ge0}t^s f(s)g(s)$ we have
\[
 \langle Rf,g\rangle=\langle f,Lg\rangle,\qquad LR=wI,\qquad L1=0.
\]
For the first identity interchange the sums with $i<s$.
For the second, put $Pf(s)=\sum_{i<s}f(i)$ and
$Tf(s)=\sum_{k\ge0}t^kf(s+k)$. Direct summation gives
$TPf=WPf+zTf$, so $TRf=WPf$ and $LRf=Wzf$.
Thus $p_i=R^i1$ satisfy
$\langle p_i,p_j\rangle=\mathbf 1_{i=j}w^i W$. This is a
geometric-weight case of Meixner orthogonality \cite{Meixner}.

Choose $b$ of the $n$ factors and $c$ of the $r$ factors in
\eqref{grid} to contribute operators instead of $U$.
In $(L_1+L_2)^b(R_1+R_2)^c1$ let $p$ lowering and $i$ raising
operators act on the first coordinate. A nonzero diagonal
contribution requires
\[
 i-p=(c-i)-(b-p)\ge0 .
\]
Equivalently, $b+c=2j$, $b\le j$ and $i=p+j-b$. Each such term
contributes $w^jW$ before the binomial factors.
The sum of their multiplicities is
$\sum_p\binom bp\binom c{j-p}=\binom{2j}j$.
Restoring the choices of $b,c$ and the unused factors $U$, we obtain
\[
 \sum_{m\ge0}E_{k,n}(m)t^m=
 W\sum_{j=0}^r\binom{2j}j
   \left(\sum_{b=0}^j\binom nb\binom r{2j-b}\right) U^{n+r-2j}w^j
 \qquad (r\le n).
\]
Clearing the common denominator $(1-t)^{n+r+1}$ gives \eqref{gamma}.

\subsection*{Rotation to the real axis}
Let $C_m$ denote the Ehrhart polynomial of the $m$-dimensional cross
polytope. In the coordinate $z=(-1+\ii y)/2$ the monic polynomials
$P_m(y)=m!\ii^{-m}C_m(z)$ satisfy \cite{HKM}
\begin{equation}\label{cross}
 P_0=1,\quad P_1=y,\quad P_{m+1}=yP_m-m^2P_{m-1}.
\end{equation}
For completeness, put $F_j(t)=U^jW$. Equation~\eqref{grid} with
$r=0$ identifies its coefficients with $C_j(m)$. Differentiation
gives $(j+1)F_{j+1}=(2t\,d/dt+1)F_j+jF_{j-1}$ for $j\ge1$.
Taking coefficients and rotating gives \eqref{cross}.
Successive terms have strictly interlacing real zeros by sign induction. The identity $4t=(1+t)^2-(1-t)^2$ in the Ehrhart series
gives
\begin{equation}\label{crossmix}
 E_{k,n}(z)=\sum_{j\le\min(r,\lfloor d/2\rfloor)}
 \frac{\gamma_j}{4^j}\sum_{i=0}^j(-1)^i\binom ji C_{d-2i}(z).
\end{equation}
In the rotated polynomial $4^r d!\ii^{-d}E_{k,n}$ the coefficient of
$P_{d-2i}$ is $\fall d{2i}\sum_{j\ge i}4^{r-j}\binom ji\gamma_j$.
Here $\fall d{2i}=d!/(d-2i)!$.

\section{Transfer on the full real axis}\label{transfer}
Suppose $n\ge k$ and set $L=n-k$. The row $(A_s,B_s)$ expresses
$P_{L+s}$ in the reference pair $(P_L,-L^2P_{L-1})$. Start with
$(1,0),(y,1)$ and use \eqref{cross} for both components, also when
$L=0$ (set $P_{-1}=0$). Extend rows by linearity and set
$\delta(F,G)=A_FB_G-B_FA_G$. In this section let
$F=d!\ii^{-d}E_{k,n}$ and $G=(d+1)!\ii^{-d-1}E_{k+1,n}$.
For a previous row $H$ one has
\begin{equation}\label{three}
 \delta(H,F)G+\delta(F,G)H=\delta(H,G)F .
\end{equation}
If $H\prec F$ in the real coordinate and the first two minors in
\eqref{three} are positive on $\RR$, $G$ and $H$ have opposite signs at
each zero of $F$. Signs between consecutive zeros and at the two ends
give $\deg F+1$ distinct zeros of $G$. This proves $F\prec G$.
Transporting the previous rows from $L+1$ to $L$ multiplies their
minor by $(L+1)^2$. For $k=1$, use $H=P_{n-1},F=P_n$ with minor one.

Write $u=y^2$. The determinant of the rows of two basis terms with
indices $s<t$ has degree $t-s-1$ in $y$. This follows by applying
\eqref{cross} in the second index, starting with consecutive rows whose
determinant is a positive product of squares. Thus $\delta(F,G)$ has
degree at most $k-1$ in $u$. The parity of each row follows from \eqref{cross}.
Since consecutive polynomials have opposite parity, the minor is even.
For example, at $k=1$ the two scaled rows are $(y,1)$ and
$((4+2n)(y^2-n^2)+2n^2(n+1),(4+2n)y)$. Their minor is $2n^2$.

\section{A finite certificate for an unbounded parameter}
For the uniform finite computation, multiply the two rows by
$4^{k-1},4^k$, respectively, and denote their minor by $\delta_*$. Set
$v=n-k$ and $s_k(n)=n!(n+k-1)!/(n-k)!^2$. For $1\le k\le64$ we obtain the exact polynomial identities
\begin{equation}\label{Newton}
 \delta_*=s_k(n)\sum_{h=0}^{k-1}\binom vh D_h(u).
\end{equation}
The $D_h$ are the forward differences at $v=0$ of $\delta_*/s_k$.
To certify the identity, observe that $A_s,B_s$ have degrees at most
$s,s-1$ in $n$ and the $i$th basis coefficient has degree at most
$2i+k-1$ for $F$ and $2i+k$ for $G$. Thus the two sides of
\eqref{Newton} have degrees at most $6k-3,4k-2$ in $n$. Substitution
of $n=k,\ldots,7k-3$ compares every coefficient of $u$ at $6k-2$
distinct integers.

For each $D_h(u)=\sum b_i u^i$ of degree at most $r=k-1$, substitute
$u=x/(1-x)$ and multiply by $(1-x)^r$. Up to a positive common scale,
its Bernstein coefficients are $b_i i!(r-i)!$. A nonnegative
Bernstein vector with positive endpoints proves positivity throughout
the closed interval. Midpoint subdivision gives such vectors in every
case. The computation used $2{,}080$ Newton rows, $12{,}352$
interpolation points and $26{,}110$ positive leaves of depth at most
13. Thus \eqref{Newton} is positive for every $u\ge0$ and integer
$v\ge0$. The rows have positive leading coefficients as polynomials in $y$
by \eqref{crossmix}. For fixed $n$, start at $k=1$ and apply
\eqref{three} successively. At the largest real zero of $F$ the sign
of $H$ is positive, so $G$ is negative. At the smallest zero of $F$,
$G$ has sign $(-1)^{\deg F}$. These signs supply the two exterior
zeros. The intermediate intervals supply $\deg F-1$ more, proving
Theorem~\ref{main}.

\section{Reproduction and verification scope}
One can reconstruct the certificate using only integer and rational
arithmetic. For each $k$, take the initial rows $(1,0)$ and $(y,1)$ of Section~2, compute both scaled sums in \eqref{crossmix} and divide
their determinant by $s_k(n)$ at the first $k$ samples. Keep the first
entry of each successive difference table. Clear denominators and divide
by the positive gcd of each coefficient vector. The script
\texttt{compare.py} checks all remaining interpolation conditions and
compares the primitive vectors with \texttt{TransferRows.lean}.

The file \texttt{KGraphTheorem.lean} proves
\texttt{Koelbl.Lattice.complete\_split}. Its only numerical hypotheses
are $1\le k$, $k\le64$ and $k\le n$. The proof defines both polynomials by
the cardinalities of the integer points of the actual dilated convex hulls
and proves existence, uniqueness and strict interlacing. The files
\texttt{KGraphHull.lean}, \texttt{KFullPoints.lean} and
\texttt{KPointsSeries.lean} implement the direct enumeration.
\texttt{KGridFormula.lean} evaluates its series. The rotation and
transport steps are formalized independently of the references.

The Lean certificate checks $6k-1$ samples per $k$, or 12,416 in total,
which allows the weaker degree bound $6k-2$ for the interpolation.
Its finite computations use native evaluation, so the trusted
dependencies include \texttt{Lean.ofReduceBool}. The lattice enumeration
itself uses no native evaluation. Run \texttt{python3 check\_lean.py}
in the \href{https://aixiv.online/src/2612.04105v1}{Lean 4.19.0 source archive} after fetching the Mathlib cache.
The Python reconstruction is optional.

\paragraph{Contributions.} Mingon Kim selected the research direction.
OpenAI Codex developed the proof, wrote the text and ran the checks.


\begin{thebibliography}{9}\small
\bibitem{Meixner} NIST Digital Library of Mathematical Functions,
Hahn class, \href{https://dlmf.nist.gov/18.19}{Section 18.19} and
\href{https://dlmf.nist.gov/18.23}{Section 18.23}.
\bibitem{prior} M. Kim, finite interlacing certificates for complete
multipartite graphs, \href{https://aixiv.online/abs/2612.04092v2}{aiXiv 2612.04092v2}.
\bibitem{Koelbl} M. K\"olbl, \emph{On a conjecture concerning the roots
of Ehrhart polynomials of symmetric edge polytopes from complete
multipartite graphs}, arXiv:2404.02136 (2024), Conjecture 4.8.
\href{https://arxiv.org/abs/2404.02136}{arXiv}.
\bibitem{HKM} A. Higashitani, M. Kummer, M. Micha{\l}ek,
Interlacing Ehrhart polynomials of reflexive polytopes,
\emph{Selecta Math. (N.S.)} \textbf{23} (2017), 2977--2998.
\href{https://doi.org/10.1007/s00029-017-0350-6}{DOI}.
\bibitem{OT1} H. Ohsugi, A. Tsuchiya, The $h^*$-polynomials of locally
anti-blocking lattice polytopes and their $\gamma$-positivity,
\emph{Discrete Comput. Geom.} \textbf{66} (2021), 701--722.
\href{https://doi.org/10.1007/s00454-020-00236-6}{DOI}.
\bibitem{OT2} H. Ohsugi, A. Tsuchiya, Reflexive polytopes arising from
bipartite graphs with $\gamma$-positivity associated to interior
polynomials, \emph{Selecta Math. (N.S.)} \textbf{26} (2020), 59.
\href{https://doi.org/10.1007/s00029-020-00588-0}{DOI}.
\bibitem{Ziegler} A. S. Ziegler, \emph{Off-line Ehrhart roots for
complete multipartite symmetric edge polytopes}, Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.23236860}{DOI}.
\bibitem{Davis} C. Davis, \emph{Higashitani--Kummer--Micha{\l}ek
conjecture}, exact lattice counts and a distinct counterexample to
interlacing (2026).
\href{https://itsdavis.com/solved-conjectures/results/hkm-ehrhart/proof/}{Counting proof} and
\href{https://itsdavis.com/solved-conjectures/results/hkm-ehrhart/interlacing-cl/}{interlacing witness}.
\end{thebibliography}
\end{document}